\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=25mm,right=25mm,top=24mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\theoremstyle{definition}
\newtheorem{example}{Example}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\ord}{\operatorname{ord}}

\hypersetup{pdftitle={One more observation: how run length changes the order of information},pdfauthor={Giedrius Keraitis}}
\title{One more observation:\\ how run length changes the order of information}
\author{Giedrius Keraitis}
\date{28 December 2026\\[2pt]\small Version 1.3}
\begin{document}
\maketitle

\begin{abstract}
A hidden system can be restarted, with at most $L$ observations per run. For a weak signal of unknown sign and magnitude, a polynomial order $R$ determines the fixed-confidence cost of learning the sign, of order $u^{-2R}$ as the scale $u$ tends to zero at fixed $L$. This holds under adaptive stopping and interleaving. One extra observation can change the cost from order $u^{-66}$ to $u^{-6}$ at lengths eleven and twelve. The largest finite order $\rho(L)$ equals $4L-11$ for $4\le L\le8$. Real certificates attain this value for $L=9,10,11$, where maximality remains open. A Chebyshev construction gives $\rho(L)\ge4L-4\sqrt{2L}-O(L^{1/4})$. For each of the polynomial Li\'enard degree pairs $(n,n)$, $(n,n-1)$ and $(n-1,n)$ it yields at least $2n-2\sqrt{2n}-O(n^{1/4})$ small hyperbolic limit cycles at one weak focus. This attains the leading coefficient of the Christopher--Lynch prediction from below. For $n=6,7$ we obtain the exact finite-focus counts eight and ten. For $n=8,9,10$ we certify at least twelve, fourteen and sixteen.
\end{abstract}

\section{Introduction}

How much can one extra observation change the cost of a statistical decision that is already possible? Suppose that a system can be restarted at will, but each preparation can be followed for at most $L$ steps. The signal is $\theta=ua$, with a small known scale $u$ and an unknown amplitude $a$ bounded away from zero. Both its sign and its magnitude are to be estimated.

If $|a|$ were known, the first odd power of $\theta$ in the likelihood would determine the order of the sign cost. With unknown magnitude, the opposite sign at a slightly different magnitude can produce the same law to much higher order. We call the order that survives this compensation the \emph{effective order} $R$. Our results connect three questions.

\begin{enumerate}
\item What determines the cost? At fixed $L$ the two terms are $u^{-2R}$ for the sign and $\varepsilon^{-2}u^{-2m}$ for precision, where $m$ is the first nonconstant likelihood order (Theorem~\ref{thm:fixed}). Theorem~\ref{thm:long} gives their dependence on $L$ beyond a model-dependent length.
\item How large can a jump be? Every pair of polynomials of degree at most $L$ with $p=t^2+\cdots$ and $q=O(t^3)$ can be realised at length $L$ with order three at length $L+1$ (Theorem~\ref{thm:jump}). We give general bounds, exact maxima through length eight, and certified lower bounds through length eleven (Theorems~\ref{thm:bounds} and~\ref{thm:exact}, Proposition~\ref{prop:witness}).
\item What does the same construction imply for oscillators? Theorem~\ref{thm:cheb} gives a family of arbitrarily long runs with $\liminf\rho(L)/L\ge4$. Its regularity gives three families of weak foci with a prescribed number of small cycles (Theorem~\ref{thm:three}). At shorter lengths we use separate certified examples (Corollary~\ref{cor:cycles}).
\end{enumerate}

The companion paper \cite{short} treats two fixed alternatives. Balanov, Bendory and Edidin \cite[Theorems 4.7 and 4.9, Example 2.10]{bbe} give a two-order law for independent samples and describe compensation between different degrees. Here the sample is a run whose law changes with its length, and runs may be stopped and interleaved. The multiplicity approach to Li\'enard systems goes back to Christopher and Lloyd \cite{cl} and Gasull and Torregrosa \cite{gt}. Section~\ref{sec:lienard} distinguishes a weak focus from the cycles that can be produced by perturbing it.

\section{Model}\label{sec:model}

The visible state $H$ lies in a finite set $\cH$. A step $e$ shows the new visible state $H'$ and determines a known bijection $T_e$ between the $d$ hidden states above $H$ and the $d$ hidden states above $H'$. The base law $p_0(e\mid H)$ has finite support and gives an irreducible visible chain. Periodic chains are allowed. At the start of a run $H$ is drawn from the stationary law of this chain and shown for free, and the hidden state $x$ is uniform given $H$. After the step $e$ the hidden state becomes $T_ex$.

The scale $u>0$ is known. The amplitude $a\in K=[-2,-1]\cup[1,2]$ is unknown, and $\theta=ua$. The steps follow
\[
p_\theta(e\mid H,x)=p_0(e\mid H)\bigl(1+\theta z_x(H,e)\bigr),\qquad \sum_ep_0(e\mid H)z_x(H,e)=0,
\]
with $|z_x|\le b$ and $2ub\le\frac12$. Runs are independent given $a$. At any time the observer may start a new run, stop a run or continue any earlier run, using independent randomness. A paused run does not change. Each run has at most $L$ steps. The cost is the total number of steps $N$, and the number of actions is almost surely finite. We require
\[
\sup_{a\in K}\Prb_{ua}\bigl(|\hat a-a|>\varepsilon\bigr)\le\delta,\qquad 0<\varepsilon\le\tfrac18,\quad 0<\delta\le\tfrac14 .
\]
We let $C$ denote either the infimum of $\sup_a\E_{ua}N$ or the smallest guaranteed bound on $N$. We prove lower bounds for the former and upper bounds for the latter, which covers both criteria. By sign cost we mean the corresponding minimax cost of determining $\operatorname{sign}(a)$ alone. Unless specified, statements giving a power of $u$ for this cost hold at fixed $\delta$. We write $\asymp$ for equality up to constants depending only on the model, and $\asymp_L$ if they may also depend on $L$.

Carry all $d$ starting points along the same record and let $Z^i_t$ be the coefficient met by the $i$th of them at step $t$. The density of $n$ steps with respect to the base law $P_0$ is
\begin{equation}\label{eq:density}
f_n(\theta)=\frac1d\sum_{i=1}^d\prod_{t=1}^n(1+\theta Z^i_t)=1+\sum_{j=1}^n\theta^jA_{j,n}.
\end{equation}
Put $A_{j,n}=0$ for $j>n$. Under $P_0$ each $Z^i_t$ has conditional mean zero given the past. Hence every sequence $(A_{j,n})_n$ is a martingale and $f_n=\E_0[f_L\mid\cF_n]$ for $n\le L$. In particular, if $A_{j,L}=0$ then $A_{j,n}=0$ for all $n\le L$.

\section{The cost at a fixed run length}\label{sec:fixed}

Fix $L$ and put $F(t)=f_L(t)-1$. This is a polynomial in $t$ with coefficients in $L^2(P_0)$. If $F=0$ set $R=\infty$. All amplitudes then have the same law, so we consider $F\ne0$ below. Otherwise let
\[
m=\min\{j:A_{j,L}\ne0\},\qquad A=A_{m,L},\qquad p(t)=\frac{\langle F(t),A\rangle}{\|A\|^2}=t^m(1+O(t)).
\]
We use the real analytic coordinate
\begin{equation}\label{eq:coord}
w(t)=t\bigl(p(t)/t^m\bigr)^{1/m},\qquad t=T(w),\qquad F(T(w))=Aw^m+\sum_{j>m}B_jw^j .
\end{equation}
The root equals $1$ at $t=0$, so $w'(0)=1$ and $T$ exists near $0$. All $B_j$ are orthogonal to $A$ by the choice of $p$. If $m$ is odd put $R=m$. If $m$ is even let $R$ be the first odd $j$ with $B_j\ne0$, and $R=\infty$ if there is none. We call $R$ the \emph{effective order} at length $L$.

The coordinate explains the definition. For even $m$ the component along $A$ is $w^m$, which is the same at $w$ and $-w$. An opponent who may choose the size of the signal will therefore compare $w$ with $-w$, and only the odd part of the remaining components tells them apart.

\begin{theorem}\label{thm:fixed}
Fix the model and $L$. If $R=\infty$, then for all sufficiently small $u$ there are amplitudes of opposite sign for which all protocols have the same law, so the problem has no solution. If $R<\infty$, then for all sufficiently small $u$
\begin{equation}\label{eq:fixed}
C\asymp_L\log(1/\delta)\,\max\bigl\{u^{-2R},\ \varepsilon^{-2}u^{-2m}\bigr\}.
\end{equation}
The sign cost alone is then of order $\log(1/\delta)\,u^{-2R}$, up to constants depending on the model and $L$.
\end{theorem}

\begin{proof}
\emph{Separation.} Let $w=w(ua)$ and $v=w(ua')$. For small $u$ their moduli lie between $u/2$ and $3u$ and $|w-v|\asymp u|a-a'|$. We claim that
\begin{equation}\label{eq:sep}
\|f_L(ua)-f_L(ua')\|\ge c\min(u^R,\varepsilon u^m)\qquad\text{if }|a-a'|>\varepsilon .
\end{equation}
For equal signs, projection on $A$ gives at least $cu^m|a-a'|$. For opposite signs and odd $m$ it gives at least $cu^m$. Let $m$ be even, $R<\infty$, the signs opposite, and $D=\bigl||w|-|v|\bigr|$. The projection on $A$ is at least $cu^{m-1}D$, which suffices if $D\ge u^{R-m+1}$. Otherwise consider the part orthogonal to $A$. The even powers contribute a difference $O(u^{m+1}D)=O(u^{R+2})$. The odd part is $B_R(w^R-v^R)+O(u^{R+2})$, of norm at least $cu^R$. This proves \eqref{eq:sep}.

\emph{Upper bound.} Take $M$ independent runs of $L$ steps and divide the empirical frequencies of the records by their base probabilities. The support is finite, so the mean square error in $L^2(P_0)$ is $O_L(1/M)$. Choose the $\hat a\in K$ whose density is nearest. By \eqref{eq:sep}, $M=C_L\max\{u^{-2R},\varepsilon^{-2}u^{-2m}\}$ runs give $|\hat a-a|\le\varepsilon$ with probability at least $\frac78$. Take the median of $k=O(\log(1/\delta))$ independent such estimates. It fails only if at least half of them fail, which has probability at most $2^k8^{-k/2}\le\delta$.

\emph{Two hard pairs.} The local pair is $(1,1+3\varepsilon)$. Its densities differ by $O(\varepsilon u^m)$, because $F'(t)=O(t^{m-1})$. For even $m$ the global pair is
\[
a=\tfrac32,\qquad a'=T\bigl(-w(3u/2)\bigr)/u=-\tfrac32+O(u).
\]
It lies in $K$ for small $u$, and $w(ua')=-w(ua)$. So the densities differ by $O(u^R)$, and they agree if $R=\infty$. In that case the laws of all prefixes agree as well, and so do the laws of all protocols. For odd $m$ use the pair $(1,-1)$, whose densities differ by $O(u^m)$.

\emph{One stopped run.} Let $\Delta$ be the distance of the two densities in one of these pairs and let $\tau\le L$ be a stopping time. The density of a prefix is a conditional mean of $f_L$, and all base probabilities of records are bounded below. So the densities of every prefix differ by at most $C_L\Delta$ pointwise. They agree at length $0$. Since all densities tend to $1$ with $u$, the bound $\KL\le\chi^2$ gives for the laws of the stopped record
\begin{equation}\label{eq:onestop}
\KL\bigl(P^\tau_{ua}\,\|\,P^\tau_{ua'}\bigr)\le C_L\Delta^2\,\Prb_0(\tau\ge1)\le C'_L\Delta^2\,\E_{ua}\tau .
\end{equation}

\emph{Interleaved runs.} We pass from \eqref{eq:onestop} to a protocol. Cut the protocol after $n$ actions, counting free starts. Prepare in advance $n$ independent complete runs, of which the protocol uncovers prefixes, and include the randomness of the decisions in the record. The likelihood ratio of a record is $\prod_{j\le n}f_{\tau_j}^{(j)}(ua)/f_{\tau_j}^{(j)}(ua')$, where $\tau_j$ is the number of observed steps of run $j$. Indeed the conditional ratios telescope within each run, and the rule that chooses the next action is the same under both parameters. Fix the complete paths of the other runs and the random decisions. Whether the protocol asks for step $t$ of run $j$ is then determined by the start and the first $t-1$ steps of that run, so $\tau_j$ is a stopping time for run $j$. The conditional mean of its log-ratio under the first parameter is the left side of \eqref{eq:onestop} for this stopping time. Integrating and summing over $j$ gives a total divergence of at most $C\Delta^2\,\E_{ua}N$.

In both pairs $|a-a'|>2\varepsilon$, so the estimate yields a test of the two values. If the cut protocol has not decided, choose the first value. As $n\to\infty$ the errors tend to errors of at most $\delta$ each. By data processing for binary outcomes the divergence is in the limit at least $(1-2\delta)\log\frac{1-\delta}\delta\ge c\log(1/\delta)$. Hence $\E_{ua}N\ge c\log(1/\delta)\Delta^{-2}$ for each pair, and the larger of the two bounds gives \eqref{eq:fixed}. For the sign alone the global pair gives the lower bound. Nearest-density selection with the opposite-sign separation $cu^R$ gives the matching upper bound by the same median argument.
\end{proof}

A run of $L+1$ steps can be cut to $L$ steps, so \eqref{eq:fixed} shows that $R$ does not increase with $L$. If $m$ is even and finite order is reached, then $R\ge3$.

\section{One more step}\label{sec:jump}

For real polynomials $p=t^2+\cdots$ and $q$ let $w=t\sqrt{p(t)/t^2}$ and $t=T(w)$ as above. Let $R(p,q)$ be the first odd exponent with a non-zero coefficient in $q(T(w))$, or $\infty$ if there is none.

\begin{example}\label{ex:cycle}
Let $h_1,h_2,h_3$ be independent uniform hidden signs, constant during a run, and $h_4=h_1h_2h_3$. The visible phase moves cyclically through thirteen distinguishable positions
\[
a,\ b,\ c,\ 0,\ 0,\ 0,\ d_1,\ d_2,\ d_3,\ d_4,\ 0,\ 0,\ 0 .
\]
In each phase one sees a sign $\pm1$ with probabilities $(1\pm\theta v)/2$, where
\[
v_a=h_1,\quad v_b=h_2,\quad v_c=h_1(1+h_2s_b),\quad v_0=0,\quad v_{d_i}=h_i,
\]
and $s_b$ is the sign seen in phase $b$. The visible state in phase $c$ stores $s_b$. If a run starts there, $s_b$ is a fair coin independent of the hidden signs.

\emph{Four steps.} No window of four steps meets both active groups. If it contains $a,b,c$ its density is $1+(t^2+t^3)s_as_c$. If it is $d_1,\dots,d_4$ its density is $1+t^4s_{d_1}s_{d_2}s_{d_3}s_{d_4}$. All other windows have density $1$. So $F=Ap+Bq$ with $A\perp B$, $p=t^2+t^3$ and $q=t^4$. Here $w=t\sqrt{1+t}$ and $T(w)=w-\frac12w^2+O(w^3)$, so $q(T(w))=w^4-2w^5+\cdots$ and $R=5$.

\emph{Five steps.} The window $c,0,0,0,d_1$ now fits. Its density is $1+t^2s_cs_{d_1}$, without a cubic term. Hence $A_{2,5}$ and $A_{3,5}$ are linearly independent. The coefficient of $w^3$ in \eqref{eq:coord} is the part of $A_{3,5}$ orthogonal to $A_{2,5}$, and $R=3$.

By \eqref{eq:fixed} the sign has cost of order $u^{-10}$ with runs of four steps and of order $u^{-6}$ with runs of five. If $|a|$ is known, the densities at $\pm\theta$ differ by $2t^3A_{3,L}$ at both lengths, and the cost is of order $u^{-6}$ in both cases. The whole gain comes from the unknown size.
\end{example}

\begin{theorem}\label{thm:jump}
Let $L\ge3$, and let $p=t^2+\cdots$ and $q=O(t^3)$ be real polynomials of degree at most $L$, $q\ne0$. There is a system of Section~\ref{sec:model} whose effective order is $R(p,q)$ at run length $L$ and $3$ at run length $L+1$.
\end{theorem}

\begin{proof}
\emph{One group.} Let $n\ge3$ and $P(t)=\sum_{j=2}^nc_jt^j$. Take independent uniform hidden signs $X,Y_2,\dots,Y_{n-1}$ and $n$ successive phases with coefficients
\[
v_1=X,\qquad v_i=Y_i\ (2\le i\le n-1),\qquad v_n=X\sum_{j=2}^nc_j\prod_{i=2}^{j-1}Y_is_i,
\]
where $s_i$ is the sign seen in phase $i$. The visible state stores the signs seen so far in the current group. They are deleted when the next group begins. Under the base law the phase is uniform and any stored signs are independent fair signs. Every memory pattern is reachable after a reset, so the finite visible chain is irreducible. At a fresh start the hidden signs are independent of this visible memory. In a complete window, averaging over the hidden signs leaves only products in which $X$ occurs twice and each $Y_i$ an even number of times. Therefore
\[
\E\prod_{i=1}^n(1+ts_iv_i)=1+s_1s_n\sum_{j=2}^nc_j\,t^2\,t^{j-2}=1+s_1s_nP(t).
\]
If the first or the last phase is missing, no product contains $X$ twice. Products containing $X$ once and products of distinct $Y_i$ have mean zero. So every incomplete window of the group has density $1$.

\emph{Three groups.} Let the visible phase run cyclically through three groups with independent hidden signs. Use a group of $L$ phases for $p$, a group of $L$ phases for $q$, and a group of $L+1$ phases for the polynomial $t^3$. The coefficients are bounded, so the model is admissible for small $u$. The cycle has $3L+1$ phases. So a window of at most $L+1$ steps does not return to a group that it has left, and its density is the product of the densities of its parts in the groups it meets.

A window of $L$ steps contains the first or the second group completely only if it equals that group, and it never contains the third. So $F=Ap+Bq$, where $A$ and $B$ are non-zero and live on different windows. As $q=O(t^3)$, we get $m=2$ and $A_{2,L}=A$, and $p$ is the polynomial of Section~\ref{sec:fixed}. By orthogonality $R=R(p,q)$.

A window of $L+1$ steps contains at most one complete group. On the window that equals the third group, $F=s_1s_{L+1}t^3$. There $A_{3,L+1}\ne0$ and $A_{2,L+1}=0$. On windows that contain the first group, $A_{2,L+1}\ne0$. So the part of $A_{3,L+1}$ orthogonal to $A_{2,L+1}$ is non-zero. This part is the coefficient of $w^3$, because the substitution $t=T(w)$ changes $F$ in degree three only by a multiple of $A_{2,L+1}$. Hence $R=3$.
\end{proof}

The theorem includes $R(p,q)=\infty$. For each fixed $L\ge4$, use $p=t^2$ and $q=t^4$. In the resulting system runs capped at $L$ never reveal the sign, and runs capped at $L+1$ reveal it at cost of order $u^{-6}$. Theorem~\ref{thm:jump} reduces the question of how much one step can be worth to the possible values of $R(p,q)$.

\section{Which orders are possible}\label{sec:orders}

Let $\rho(L)$ be the largest finite effective order over all systems observed for $L$ steps. If $m$ is odd then $R=m\le L$. If $m$ is even, $R$ is the smallest value of $R(p,q)$ over the components $q$ of $F$ orthogonal to $A$, with the obvious definition of $R(p,q)$ for $p=t^m+\cdots$. All these polynomials have degree at most $L$, and $\ord q>m$.

\subsection{Two descriptions of the order}

Let $\ord p=m$ be even and put $\sigma(t)=T(-w(t))=-t+O(t^2)$. This is the solution of $p(\sigma)=p$ near $-t$. The difference $q(\sigma(t))-q(t)$ is minus twice the odd part of $q\circ T$ at $w(t)$, so
\begin{equation}\label{eq:sigma}
R(p,q)=\ord_{t=0}\bigl(q(\sigma(t))-q(t)\bigr).
\end{equation}
The next lemma describes the case $m=2$ without a coordinate.

\begin{lemma}\label{lem:shear}
Let $\ord p=2$ and $\ord q\ge3$. Then $R(p,q)$ is the smallest odd order of an element of the ring $\mathbb R[[p,q]]\subset\mathbb R[[t]]$, or $\infty$ if all orders are even. In particular $R(p+\lambda q,q)=R(p,q)$ for every real $\lambda$.
\end{lemma}

\begin{proof}
Write $q=S(p)+r$, where $S$ is a power series and $r$ is the odd part of $q$ in the variable $w$. The ring is $\mathbb R[[p,r]]$, and each of its elements is $S_1(p)+rS_2(p,r)$. The first summand has even order or is zero. The second has order at least $\ord r=R(p,q)$. So an element of odd order has order at least $R(p,q)$, and $r$ attains it. The ring does not change when $p$ is replaced by $p+\lambda q$, and $\ord(p+\lambda q)=2$.
\end{proof}

So the order depends only on the plane spanned by $p$ and $q$, up to a rescaling of $t$. This freedom also appears in \cite[Proposition~3.9]{gt}. It removes one coefficient and explains a discrepancy in a parameter count. Consider the pairs
\begin{equation}\label{eq:main}
p=t^2+t^3+\sum_{k=4}^Lc_kt^k,\qquad q=t^4+\sum_{k=5}^Lb_kt^k .
\end{equation}
They have $2L-7$ free coefficients. If each coefficient could be used to satisfy one of the conditions at $w^5,w^7,\dots$, the order $4L-9$ would be reached. By Lemma~\ref{lem:shear} we may take $c_4=0$, so only $2L-8$ coefficients count, and the expected order is $4L-11$. The parameter count of Christopher and Lynch \cite[Section~6]{cly} predicts the corresponding focus benchmark. Section~\ref{sec:prediction} compares the two problems.

\subsection{Bounds for all lengths}

\begin{theorem}\label{thm:bounds}
For $L\ge3$ we have $\rho(L)\le(L-1)(L-2)+1$. For odd $L\ge5$ we have $\rho(L)\ge3L-8$, and for even $L\ge6$ we have $\rho(L)\ge3L-11$.
\end{theorem}

\begin{proof}
\emph{Upper bound.} Let $R(p,q)$ be finite. If $\deg p\le L-1$ leave $q$ unchanged. If $\deg p=L$ subtract a multiple of $p$ from $q$ to get $\deg q\le L-1$. This does not change \eqref{eq:sigma}. So one of the two polynomials has degree at most $L-1$. Put
\[
P(x,t)=\frac{p(x)-p(t)}{x-t},\qquad Q(x,t)=\frac{q(x)-q(t)}{x-t}.
\]
The smooth germ $x=\sigma(t)$ satisfies $P=0$. Let $P_1$ be the irreducible complex factor of $P$ that vanishes on it. On the germ $x-t=-2t+O(t^2)$, so $Q(\sigma(t),t)$ has order $R-1$ by \eqref{eq:sigma}. This is finite, so $P_1$ does not divide $Q$. The intersection multiplicity of $P_1$ and $Q$ at the origin is at least $R-1$, and by Bezout's theorem it is at most $(L-1)(L-2)$.

\emph{Lower bound.} Let $L\ge5$ be odd and
\[
p=t^2+t^{L-2},\qquad q=t^4+2t^L=p^2-t^{2L-4}.
\]
Then $R(p,q)=R(p,t^{2L-4})$. Here $w=t\sqrt{1+t^{L-4}}$ and $T(w)=w-\frac12w^{L-3}+\cdots$. The remaining terms of $T$ have exponents $1+k(L-4)$ with $k\ge2$. So
\[
T(w)^{2L-4}=w^{2L-4}-(L-2)w^{3L-8}+\cdots,
\]
and $3L-8$ is the first odd exponent. Theorem~\ref{thm:jump} realises the pair. For even $L$ use $L-1$.
\end{proof}

The two bounds are related to the multiplicity estimates and constructions for weak foci in \cite{gt}. Here the upper bound also covers even $m>2$. The computation with $p^2$ replaces their multiplicity argument. For large $L$ the lower bound is superseded by Theorem~\ref{thm:cheb}. The upper bound also makes the definition of $R$ a finite computation: for even $m$ it is enough to expand $F(T(w))$ up to degree $(L-1)(L-2)+1$.

\subsection{\texorpdfstring{Exact values for $L\le8$}{Exact values for L up to 8}}

\begin{theorem}\label{thm:exact}
$\rho(3)=3$ and $\rho(L)=4L-11$ for $L=4,5,6,7,8$.
\end{theorem}

\begin{proof}
For $L=3$ use Theorem~\ref{thm:bounds} and the pair $(t^2,t^3)$ in Theorem~\ref{thm:jump}. Let $L\ge4$. If $\ord q$ is odd, then $R=\ord q\le L$. If $p$ is even, then $R$ is the first odd exponent of $q$, at most $L$, or $\infty$. So let $\ord q$ be even and let $j$ be the first odd exponent in $p$. A real rescaling of $t$ makes the coefficient of $t^j$ equal to one, and $q$ may be normalised to have leading coefficient one.

For $m=2$ and $j<\ord q$, Lemma~\ref{lem:shear} allows us to set the coefficient of $p$ at degree $\ord q$ to zero. For given $m$, $j$ and $\ord q$ the coefficients of the odd powers of $w$ in $q(T(w))$ are polynomials in the free coefficients of $p$ and $q$. Let $I_n$ be the ideal generated by those at exponents up to $n$, and let $n_0=(L-1)(L-2)+1$. By the proof of Theorem~\ref{thm:bounds}, a common zero of $I_{n_0}$ has $R=\infty$. For the normalised branches below, the largest finite order over $\mathbb C$ is therefore the first odd $n$ for which $I_n$ and $I_{n_0}$ have the same zeros. This is decided by Gr\"obner bases over $\mathbb Q$. Table~\ref{tab:branches} lists the results. The complex solutions are used for an upper bound on the real problem. The maximum over the branches is $4L-11$ for each $L$.

\emph{How the program checks the ideals.} Work in $t$ with $W=t^2(p(t)/t^m)^{2/m}=w^2$. In increasing even degrees $2i$ subtract the current coefficient of $t^{2i}$ times $W^i$ from $q$. This leaves the odd powers in $w$ unchanged. The remaining odd coefficients in $t$ and those in $w$ are related by a triangular transformation with diagonal one, since $T(w)=w+O(w^2)$ and only odd powers of $t$ remain. Up to degree $L$ each free odd coefficient of $q$ occurs additively in its own row and does not enter the even eliminations. It can therefore be solved for and omitted. For the other rows the program tests radical containment by adjoining $1-zh$ for each needed generator $h$ of $I_{n_0}$. The resulting ideal contains $1$ exactly when $h$ vanishes at all zeros of the tested prefix. The reverse containment of zero sets follows from inclusion of the ideals.

It remains to find real pairs. For $L=4$ take $p=t^2+t^3$, $q=t^4$, and for $L=5,6$ take
\begin{align*}
p&=t^2+t^3-\tfrac34t^4,& q&=t^4+2t^5,\\
p&=t^2+t^3-\tfrac43t^5-\tfrac49t^6,& q&=t^4+2t^5+\tfrac{17}9t^6 .
\end{align*}
For $L=7,8$ the real witnesses are given by Proposition~\ref{prop:witness} below, whose proof is independent of the upper-bound calculation.
\end{proof}

\begin{table}[htbp]
\centering\small
\caption{Largest finite order over $\mathbb C$ in each branch. Here $m=\ord p$, $j$ is the first odd exponent of $p$, and $\ord q$ is even. Branches with odd $\ord q$ or even $p$ have order at most $L$ or $\infty$.}\label{tab:branches}
\begin{tabular}{ccc@{\qquad}rrrrr}
\toprule
$m$&$j$&$\ord q$&$L=4$&$5$&$6$&$7$&$8$\\
\midrule
2&3&4&5&9&13&17&21\\
2&3&6&--&--&7&15&19\\
2&3&8&--&--&--&--&9\\
2&5&4&--&7&7&13&19\\
2&5&6&--&--&9&9&9\\
2&5&8&--&--&--&--&11\\
2&7&4&--&--&--&9&9\\
2&7&6&--&--&--&11&11\\
2&7&8&--&--&--&--&13\\
\addlinespace
4&5&6&--&--&7&11&15\\
4&5&8&--&--&--&--&9\\
4&7&6&--&--&--&9&9\\
4&7&8&--&--&--&--&11\\
\addlinespace
6&7&8&--&--&--&--&9\\
\midrule
\multicolumn{3}{l}{maximum}&5&9&13&17&21\\
\bottomrule
\end{tabular}
\end{table}

For small $L$ the elimination can be followed by hand. For $L=6$ in the main branch, with $c_4$ free, the conditions at $w^5,w^7,w^9$ determine $b_5,b_6,c_6$. The coefficient of $w^{11}$ is then $\frac{13}9(2c_4-c_5)(6c_4-3c_5-4)$. If $c_5=2c_4$, both polynomials are polynomials in $h=t^2+t^3$ and $R=\infty$. If $c_5=2c_4-\frac43$, the coefficient of $w^{13}$ is $\frac{304}{27}$ for every $c_4$, as Lemma~\ref{lem:shear} predicts.

\subsection{Certified real examples through length eleven}\label{sec:cert}

\begin{proposition}\label{prop:witness}
For each $L\in\{7,8,9,10,11\}$ there is a real pair \eqref{eq:main} with $c_4=0$, both degrees exactly $L$, and
\[
 R(p,q)=4L-11,\qquad c_{L-1}b_L-c_L b_{L-1}\ne0.
\]
At this pair the odd coefficients of $q(T(w))$ at $5,7,\ldots,4L-13$ have an invertible Jacobian with respect to the coefficients $b_5,\ldots,b_L,c_5,\ldots,c_L$.
\end{proposition}

\begin{table}[htbp]
\centering\small
\caption{Certified witnesses. $B$ is the first odd coefficient and $D$ the leading minor. Both are rounded for display. The last column gives the sign-cost exponent for the constructed system. Each row uses a different system.}\label{tab:real}
\begin{tabular}{rrrrrl}
\toprule
$L$ & $R$ & $B$ & $D$ & $2R$ & Status of $R$ for $\rho(L)$\\
\midrule
7&17& $7.05174235$ & $-0.716738$ &34& maximum\\
8&21& $36.17291865$ & $-0.998271$ &42& maximum\\
9&25& $0.65118320$ & $-0.044826$ &50& lower bound\\
10&29& $6.04768\cdot10^{-7}$ & $-2.86494\cdot10^{-6}$ &58& lower bound\\
11&33& $-3.91384456$ & $0.039222$ &66& lower bound\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
\emph{A square system.} Set $R=4L-11$, $n=(R-3)/2=2L-7$, and put
\[
 p=t^2+t^3+\sum_{j=5}^{L} c_j t^j,\qquad
 S(X)=X^2+\sum_{j=3}^n a_j X^j,\qquad Q_i=[t^i]S(p(t)).
\]
There are $3L-13$ variables $x=(c_5,\ldots,c_L,a_3,\ldots,a_n)$ and as many equations
\begin{equation}\label{eq:square}
 \mathcal G(x)=(Q_{L+1},\ldots,Q_{R-2})=0.
\end{equation}
At a root take $q=\sum_{i=4}^L Q_i t^i$ and $\widetilde S(X)=S(X)-Q_{R-1}X^{n+1}$. Since $p^{n+1}=t^{R-1}(1+(n+1)t+O(t^2))$,
\begin{equation}\label{eq:oddlead}
 q(t)-\widetilde S(p(t))=B t^R+O(t^{R+1}),\qquad B=(n+1)Q_{R-1}-Q_R.
\end{equation}
Now $\widetilde S(w^2)$ is even and $T'(0)=1$. Thus $B\ne0$ suffices for the claimed order. The derivatives for the certificate are
\[
 \partial_{c_j}Q_i=[t^{i-j}]S'(p(t)),\qquad \partial_{a_j}Q_i=[t^i]p(t)^j.
\]

\emph{Existence and regularity.} The files \texttt{data7.json} through \texttt{data11.json} specify integer numerators for a centre $x_0$ and a square matrix $A$, both with denominator $10^{100}$. The box $X$ is given by $\|x-x_0\|_\infty\le10^{-40}$. The program \texttt{verify\_bounds.py} uses integer interval endpoints on the same grid, with products rounded outwards. For each of the five boxes it verifies
\begin{equation}\label{eq:contraction}
 \|A\mathcal G(x_0)\|_\infty<10^{-65},\qquad
 \sup_{x\in X}\|I-A D\mathcal G(x)\|_\infty<10^{-12}.
\end{equation}
The matrix norm is the maximum absolute row sum. The map $x\mapsto x-A\mathcal G(x)$ is a strict contraction of $X$ into its interior. Since $A D\mathcal G(x)$ is invertible, so are $A$ and $D\mathcal G(x)$. The unique fixed point solves \eqref{eq:square}. Throughout $X$ the intervals for $B$, $c_L$, $Q_L$ and $D=c_{L-1}Q_L-c_L Q_{L-1}$ all exclude zero. The output \texttt{verified.txt} gives enclosures. The decimal approximations in Table~\ref{tab:real} serve only to indicate the sizes of these quantities.

\emph{The odd coefficients.} Allow $q=t^4+\sum_{j=5}^L b_j t^j$ to vary independently and impose the equations
\[
 [t^i]\big(q-S(p)\big)=0,\qquad 5\le i\le R-2 .
\]
Their square Jacobian in $(b_5,\ldots,b_L,x)$ is invertible by the identity block for the first $L-4$ rows and the certified block $-D\mathcal G$. Substituting $t=T(w)$ changes the rows by an invertible triangular transformation at a root. Indeed, the terms from differentiating $T$ vanish to the required order, since the residual is $O(t^{R-1})$ and a variation of $T$ is $O(w^2)$. In the new coordinate the even equations eliminate $a_3,\ldots,a_n$ with diagonal $-1$. The odd equations are precisely the odd coefficients of $q(T(w))$ at $5,7,\ldots,R-2$. They are independent of the $a_j$. Their Jacobian in the remaining variables is therefore invertible.
\end{proof}

For $L=11$ the system in Theorem~\ref{thm:jump} thus has sign cost of order $u^{-66}$ at length eleven and $u^{-6}$ at length twelve for fixed failure probability. These exponents concern $u\downarrow0$ for fixed systems. They do not predict finite budgets by themselves, as the small coefficient in the row $L=10$ illustrates. For estimation at shrinking accuracy the local cost must also be included.

\subsection{Chebyshev centres at arbitrary lengths}\label{sec:cheb}

The certificates above reach a high order at individual lengths. We now construct a regular family at every length. We keep one degree in reserve on the first polynomial for the application in Section~\ref{sec:three}. Write
\[
 V_j=t^3\mathbb R[t]_{\le j-3},\qquad
 o_i(p,q)=[w^i]q(T_p(w)),\quad p(T_p(w))=w^2,\quad T_p'(0)=1.
\]
These coefficients are real analytic in the polynomial coefficients near every $p=t^2+O(t^3)$, by inversion of $t\sqrt{p(t)/t^2}$.

\begin{theorem}[Chebyshev construction]\label{thm:cheb}
Let $L\ge4$ and $2\le d\le\lfloor L/2\rfloor$ be integers. Put
\[
 K=\lfloor L/d\rfloor,\quad s=L-dK,\qquad D=D(L,d)=L-d+(d-2)K.
\]
There are real polynomials $p\in t^2+V_{L-1}$, $q\in V_L$ of exact degrees $L-1,L$ with $R(p,q)=2D+1$. The map
\[
 \mathcal J(p,q)=(o_3,o_5,\ldots,o_{2D+1})
\]
has rank $D$ there. In particular
\begin{equation}\label{eq:cheblower}
 \rho(L)\ge B(L):=1+2\max_{2\le d\le\lfloor L/2\rfloor}D(L,d).
\end{equation}
\end{theorem}

\begin{table}[t]
\centering\small
\caption{Selected optimal splits within the Chebyshev construction. The last row is a benchmark, with no assertion of maximality.}\label{tab:cheb}
\begin{tabular}{lrrrrrrrr}
\toprule
$L$ & 8 & 11 & 12 & 14 & 15 & 20 & 100 & 1000\\
\midrule
A maximising $d$ & 4 & 5 & 6 & 7 & 5 & 5 & 20 & 50\\
$B(L)$ &17&25&29&35&39&55&341&3821\\
$(B(L)-1)/2$ &8&12&14&17&19&27&170&1910\\
$4L-11$ &21&33&37&45&49&69&389&3989\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
\emph{The centre.} Write $C_d(\cos x)=\cos(dx)$ for the Chebyshev polynomial and let $\alpha=\pi/d$. Take
\[
 h(t)=\frac{2\sin^2\alpha}{d^2}\{1+C_d(t+\cos\alpha)\},\qquad
 p_0=h+e h^K,\quad q_0=h^K,\quad e=\mathbf1_{\{s>0\}}.
\]
With $t=t(\varphi)=\cos(\alpha+\varphi)-\cos\alpha$ we have
\[
 h(t(\varphi))=\frac{4\sin^2\alpha}{d^2}\sin^2(d\varphi/2).
\]
Thus $h=t^2+O(t^3)$ and $p_0,q_0$ meet the degree caps. The signed coordinate for $p_0$ is
\[
 w=-\frac{2\sin\alpha}{d}\sin(d\varphi/2)
          \sqrt{1+e h(t(\varphi))^{K-1}} .
\]
This is an odd local diffeomorphism. The odd part of $q_0$ is zero. No indecomposability assumption on $h$ is needed.

\emph{The polynomial image.} Put $U=K h^{K-1}$, $a=d(K-1)$ and $M=L+a$. Differentiating at fixed $w$ in directions $(A,B)\in V_{L-1}\times V_L$ gives
\begin{equation}\label{eq:cheblinear}
 \delta(q\circ T_p)=
 \left.\frac{F}{1+eU}\right|_{t=T_{p_0}(w)},\qquad
 F=(1+eU)B-UA.
\end{equation}
Indeed, $q'_0/p'_0=U/(1+eU)$ extends through zero. The denominator is an even analytic unit in $\varphi$, so it preserves rank on every initial segment of the odd coefficients, as does the change to $w$.

We claim that the space of numerators is precisely $V_J$ with $J=M-1+e$. If $s=0$, divide $F/t^3$ by $U$. The quotient times $t^3$ has degree at most $L-1$ and the remainder times $t^3$ has degree at most $a+2\le L$. These two polynomials give $-A,B$. If $s>0$, first restrict both variations to $V_{L-1}$. Now $F=B+U(B-A)$ and $B,B-A$ vary independently there. The same division gives all of $V_{M-1}$ since $a+2\le L-1$. Taking $B=t^L,A=0$ supplies the remaining leading degree $M$. The reverse inclusions follow from degrees and vanishing at zero.

\emph{Odd coefficients.} For all polynomials of degree at most $J$, a basis is $C_j(t+\cos\alpha)$, $0\le j\le J$. Its odd parts after substitution are $-\sin(j\alpha)\sin(j\varphi)$. The surviving frequencies form
\[
 \mathcal I=\{1\le j\le J:d\nmid j\},\qquad
 |\mathcal I|=J-\lfloor J/d\rfloor=D+1.
\]
Indeed $M=d(2K-1)+s$, and when $s=0$ the omitted frequency $M$ is a multiple of $d$. For $0\le i\le D$ the coefficient of $\varphi^{2i+1}$ in $\sin(j\varphi)$ is $(-1)^ij^{2i+1}/(2i+1)!$. Removing nonzero row and column factors gives a Vandermonde matrix at the distinct numbers $j^2$.

The restriction $F\in V_J$ imposes just the vanishing of the linear odd coefficient on this image. Its vanishing forces $F'(0)=0$ since $t'(0)\ne0$. Subtracting $F(0)$ and then the quadratic coefficient times $h$ makes $F=O(t^3)$ without changing its odd part. Hence $\mathrm d\mathcal J$ is onto at the centre.

\emph{Exact degrees.} Choose a tangent vector mapped to $(0,\ldots,0,1)$. Its numerator has degree exactly $J$. In fact, all $D+1$ surviving frequencies must occur, since the first $D$ odd coefficients starting at degree one vanish, and any $D$ columns of these rows are independent. In both cases $d\nmid J$.

If $s=0$, the leading term at $J=L+a-1>L$ forces $[t^{L-1}]A\ne0$, and $q_0$ already has degree $L$. If $s>0$, degree $J=L+a$ forces $[t^L]B\ne0$. When $\deg p_0<L-1$, we have $s\ge2$ and $L-1-a=d+s-1\ge3$. We may then add a multiple of the kernel direction
\[
 (A_*,B_*)=\big((1+U)t^{L-1-a},\,U t^{L-1-a}\big)
\]
to make $[t^{L-1}]A\ne0$ without changing $F$ or $[t^L]B$.

By the submersion theorem there is a real analytic curve through the centre with this tangent and $\mathcal J=(0,\ldots,0,\epsilon)$. To prescribe the tangent, complete $\mathcal J$ by linear coordinates on its kernel and prescribe their derivatives too. For all sufficiently small nonzero $\epsilon$ the two degrees are exact, the rank persists and the first odd order is $2D+1$. Theorem~\ref{thm:jump} gives \eqref{eq:cheblower}.
\end{proof}

\begin{corollary}[Rounding the degree split]\label{cor:round}
For $L\to\infty$ the construction satisfies
\[
 B(L)=4L-4\sqrt{2L}+O(L^{1/4}),\qquad
 \rho(L)\ge 4L-4\sqrt{2L}-O(L^{1/4}).
\]
In particular $\liminf_{L\to\infty}\rho(L)/L\ge4$.
\end{corollary}
\begin{proof}
We have $2D+1=4L+1-2(d+2K+s)$. For large $L$,
\[
 d+2K+s\ge2\sqrt{2(L-s)}+s\ge 2\sqrt{2L},
\]
since $2\sqrt{2L}-2\sqrt{2(L-s)}=2\sqrt2\,s/(\sqrt L+\sqrt{L-s})$. For the reverse estimate set
\[
 N=\lceil 2\sqrt{2L}\rceil,\quad b=\sqrt{N^2-8L},\quad
 x=(N-b)/4,\quad k=\lfloor x\rfloor,\quad d=N-2k .
\]
Then $b=O(L^{1/4})$, $x(N-2x)=L$ and with $v=x-k\in[0,1)$,
\[
 L-dk=bv+2v^2<b+2.
\]
Since $d\sim\sqrt{2L}$ and $k\sim\sqrt{L/2}$, eventually $k\ge2$ and $0\le L-dk<d$. Thus $k=K$ and $d+2K+s=N+O(L^{1/4})$. Substitution proves the assertion.
\end{proof}

The remainder estimate concerns $B(L)$. It gives no matching upper estimate for $\rho(L)$. At $L=12$ the construction gives $29$, whereas the degree-eleven witness still gives $33$ by Theorem~\ref{thm:jump} applied at length twelve. This uses a fresh realisation. The original length-eleven system itself has order three at length twelve.

\section{The connection with Li\'enard systems}\label{sec:lienard}

Consider the planar system
\[
 \dot t=y-\Phi(t),\qquad \dot y=-g(t),\qquad
 \Phi(t)=\int_0^t f(v)\,dv,\qquad G(t)=\int_0^t g(v)\,dv ,
\]
where $f,g$ are real polynomials, $g(0)=0$ and $g'(0)>0$. At the base point of a weak-focus bifurcation $f(0)=0$. We allow $f(0)$ to vary in the perturbation. We list degrees in the order $(\deg f,\deg g)$. After normalization to $g'(0)=1$ write $P=2G$ and let $w=t\sqrt{P(t)/t^2}$ with inverse $T_P$. A positive change of time, dividing the field by $dw/dt$, gives
\[
 w'=y-\Phi(T_P(w)),\qquad y'=-w .
\]
In this section $K$ denotes a positive integer. The weak-focus criterion of \cite{cl,gt} identifies order $K$ with the first nonzero odd term of $\Phi(T_P(w))$ having degree $2K+1$. The reversible case with no odd terms gives a centre. Thus
\begin{equation}\label{eq:dict}
 R(P,\Phi)=2K+1,\qquad \deg P=\deg g+1,\qquad \deg\Phi=\deg f+1.
\end{equation}
A quadratic term in $\Phi$ can be removed by subtracting a multiple of $P$. This leaves the odd coefficients unchanged. We distinguish the order of the unperturbed focus from the number of cycles obtained by varying the coefficients in a prescribed family. This distinction also appears in \cite[Section 1]{hty}.

\subsection{Local bifurcation for three degree pairs}

\begin{corollary}\label{cor:cycles}
For each $L\in\{7,8,9,10,11\}$ and each degree pair
\[
 (L-1,L-1),\qquad (L-1,L-2),\qquad (L-2,L-1),
\]
there exists a polynomial Li\'enard system with a weak focus of order $K=2L-6$ at the origin. Arbitrarily small perturbations within the same degree pair produce at least $K$ distinct hyperbolic limit cycles around that origin, all in an arbitrarily small neighbourhood of it.
\end{corollary}

\begin{proof}
\emph{The three families.} Use the certified pair in Proposition~\ref{prop:witness}, take $R=2K+1$, and let $\lambda=c_L/b_L$ vary smoothly with the pair. For the three degree pairs, respectively, use
\[
 (P,\Phi_0)=(p,q),\qquad (p-\lambda q,q),\qquad (p,q-\lambda^{-1}p).
\]
In each case add $\beta_1t+\beta_3t^3$ to $\Phi_0$ to obtain $\Phi$. The nonzero minor in Proposition~\ref{prop:witness} guarantees exact degree $L-1$ of the reduced polynomial, and both top coefficients used in $\lambda$ stay nonzero locally. All three choices have $P=t^2+O(t^3)$.

Write $o_j=[w^j]\Phi(T_P(w))$. We first show that the coefficients $o_1,o_3,\ldots,o_{R-2}$ vanish at the base point and have a regular Jacobian in $\beta_1,\beta_3,b_5,\ldots,b_L,c_5,\ldots,c_L$. The two $\beta$ parameters give a triangular block at orders one and three with unit diagonal. At $\beta_1=\beta_3=0$ these two orders vanish identically throughout the remaining parameter family. We may therefore set the two parameters to zero when checking the other block. For $P=p$ this block is regular by Proposition~\ref{prop:witness}, since adding any multiple of $p$ to $q$ adds only an even term in $w$.

\emph{Reducing the degree of $P$.} Here $P=p-\lambda q$. Use the old coordinate $v=t\sqrt{p(t)/t^2}$. At the certified point write $q=S_e(p)+r$ where $S_e=O(p^2)$ denotes the even part as a function of $p$, and $r=Bv^R+O(v^{R+2})$ is odd in $v$. Let $h$ be the local inverse of $z\mapsto z-\lambda S_e(z)$. Since $p=h(P+\lambda r)$, we have
\[
 q-S_e(h(P))=r\big(1+\lambda S_e'(h(P))h'(P)\big)+O(r^2).
\]
The multiplier has constant term one and $S_e(h(P))$ is even in $w$. Thus the leading odd coefficient is again $B$ at order $R$.

For clarity, take a parameter variation denoted by $\delta$. At fixed $w$, differentiating $P(T_P(w))=w^2$ gives the variation of $q(T_P(w))$ as
\begin{equation}\label{eq:shearD}
 \left.\frac{\delta q-(q'/p')\delta p+(q'/p')q\,\delta\lambda}
 {1-\lambda q'/p'}\right|_{t=T_P(w)} .
\end{equation}
All quotients extend analytically at zero. At the base pair, $q'/p'=S_e'(p)+O(v^{R-2})$. Up to degree $R-2$ the error does not contribute, since $\delta p,\delta q=O(t^5)$ and $q=O(t^4)$. The term containing $\delta\lambda$ is even to this order. Moreover $w^2=v^2-\lambda S_e(v^2)+O(v^R)$, so $v$ as a function of $w$ is odd through degree $R-2$ and has derivative one at zero. Thus on odd coefficients the variation in \eqref{eq:shearD} is obtained from the old variation $\delta q-(q'/p')\delta p$ at fixed $v$ by an odd change of variable and multiplication by an even unit with constant term one, through the required degree. This gives a triangular matrix with unit diagonal. The regularity claim follows.

\emph{Prescribing the lower terms.} By the inverse function theorem $o_1,o_3,\ldots,o_{2K-1}$ are local coordinates in each family, and $o_{2K+1}\to B\ne0$ as they tend to zero. Fix $0<s_1<\cdots<s_K$ and let $I_j=\int_0^{2\pi}\cos^{2j+2}v\,dv$. Define $d_0,\ldots,d_{K-1}$ by
\[
 \sum_{j=0}^K I_jd_j z^j=I_K B\prod_{i=1}^K (z-s_i^2),\qquad d_K=B.
\]
For a small positive parameter $\eta$, prescribe $o_{2j+1}=\eta^{2(K-j)}d_j$ for $0\le j<K$. Rescale $w=\eta X,\ y=\eta Y$. The even part of $\Phi(T_P(\eta X))/\eta$ is a function $E_\eta(X)=O(\eta)$ on compact sets. The odd part equals $\eta^{2K}D_\eta(X)$, where
\[
 D_\eta(X)=\sum_{j=0}^K d_j X^{2j+1}+o(1).
\]
The expansion and its derivatives on compact sets follow from analytic dependence on the parameters and the prescribed powers of $\eta$.

\emph{Return map.} Introduce a separate scalar $\xi$ in
\[
 X'=Y-E_\eta(X)-\xi D_\eta(X),\qquad Y'=-X.
\]
Take the positive $Y$-axis as section, with initial radius $s$ in a fixed compact interval inside $(0,\infty)$ containing all $s_i$ in its interior. For small $\eta,\xi$, the first return near one turn exists uniformly by transversality and smooth dependence on initial conditions and parameters. At $\xi=0$ the field is reversible under $(X,Y)\mapsto(-X,Y)$. The trajectory hits the negative $Y$-axis transversely near a half-turn, then closes by reversibility. Hence the change $\Delta(s,\eta,\xi)$ in $(X^2+Y^2)/2$ on return is identically zero at $\xi=0$ for every such $\eta$.

At $\eta=\xi=0$ the orbit is a circle. The energy derivative vanishes identically in the unperturbed field, so the variations of the path and return time contribute zero to $\partial_\xi\Delta(s,0,0)$. Integrating $-X D_0(X)$ on that circle gives $-\sum_{j=0}^K I_j d_j s^{2j+2}$. Taylor expansion in $\xi$, followed by setting $\xi=\eta^{2K}$, yields uniformly in $C^1$ on the chosen interval
\[
 \Delta(s,\eta,\eta^{2K})
 =-\eta^{2K}s^2I_K B\prod_{i=1}^K(s^2-s_i^2)+o(\eta^{2K}).
\]
After division by $\eta^{2K}$ each simple positive root persists. If $\mathcal P$ denotes the radius on return, then $\Delta=(\mathcal P^2-s^2)/2$. At each such zero $\partial_s\Delta=s(\mathcal P'-1)\ne0$ and $\mathcal P'$ is close to one. The corresponding cycles are hyperbolic. Their radii in the original coordinates tend to zero with $\eta$, and the perturbed coefficients tend to the base point.
\end{proof}

\subsection{Three exact degree pairs at every length}\label{sec:three}

\begin{theorem}\label{thm:three}
For every $L,d$ of Theorem~\ref{thm:cheb} and $n=L-1$, each exact degree pair
\[
 (\deg f,\deg g)=(n,n),\quad(n,n-1),\quad(n-1,n)
\]
admits a real weak focus of order $D(L,d)$ at the origin. Arbitrarily small perturbations within that pair produce at least $D(L,d)$ distinct hyperbolic limit cycles shrinking to the origin. In particular each family admits at least
\[
 2n-2\sqrt{2n}-O(n^{1/4})
\]
such cycles at one equilibrium as $n\to\infty$.
\end{theorem}

\begin{proof}
Use the curve $(p,q)$ from Theorem~\ref{thm:cheb}. In the order of the three degree pairs above, take
\[
 (P,\Phi_0)=(p+q,q),\qquad (p,q),\qquad (p+q,p).
\]
Since $\deg p=L-1$ and $\deg q=L$ at small nonzero $\epsilon$, the claimed degrees hold already at the weak focus, with $g=P'/2$ and $f=\Phi_0'$. All three $P$ have leading germ $t^2$. The first two pairs have the same order by Lemma~\ref{lem:shear}. In the third pair $p=P-q$, so the odd part changes sign relative to the first.

We need a regular unfolding in each family. Allow the full variations of $(p,q)$ in $V_{L-1}\times V_L$ and first evaluate at the centre, where $\epsilon=0$. For $(p+q,q)$ the variation at fixed signed coordinate is
\[
 \left.\frac{(1+eU)B-UA}{1+(e+1)U}\right|_{t=T_{p_0+q_0}(w)}.
\]
The third pair gives its negative. Relative to \eqref{eq:cheblinear}, only an even unit and an odd change of coordinate occur, since $p_0+q_0=h+(e+1)h^K$. The first $D$ odd coefficients starting at degree three therefore have rank $D$ at the centre in all three families. This rank persists simultaneously for small nonzero $\epsilon$. In particular the first $D-1$ rows have rank $D-1$ at the weak focus.

Now set $\Phi=\Phi_0+\beta t$. The row $o_1$ has derivative one in $\beta$ and zero in the other parameters. Thus $o_1,o_3,\ldots,o_{2D-1}$ are local coordinates on a suitable $D$-dimensional slice, while $o_{2D+1}\ne0$ at the base point. The scaled return-map argument in Corollary~\ref{cor:cycles} applies with $K=D$. Exact degrees persist on this slice near the base point. Optimising $d$ and applying Corollary~\ref{cor:round} gives the stated estimate.
\end{proof}

\subsection{The Christopher--Lynch prediction}\label{sec:prediction}

Use the degree caps $\deg f\le n$, $\deg g\le m$ of Christopher and Lynch \cite[pp.~1100--1101]{cly}. In the nondegenerate local problem, the unperturbed equilibrium is a fine (weak) focus, with $g'(0)>0$, and centres are excluded. Write $\widehat H_{n,m}$ for the maximal number of small real cycles bifurcating from such a focus and $H^*_{n,m}$ for its maximal finite order. In this notation their discussion recalls the estimates
\[
 \left\lfloor\frac{n+m-1}{2}\right\rfloor\le H^*_{n,m}
 \le\left\lfloor\frac{nm}{2}\right\rfloor,\qquad
 \widehat H_{n,m}\le H^*_{n,m}.
\]
The lower bound on the left is attributed there to Christopher and Lloyd \cite{cl} and concerns focus order. Attainment by real cycles requires an unfolding.

For $n,m>1$, their parameter count in \cite[Section~6, pp.~1111--1112]{cly} leads to the following prediction for the complex problem, with $a=\max(n,m)$ and $b=\min(n,m)$:
\begin{equation}\label{eq:cl}
 \mathcal C(n,m)=
 \begin{cases}
  \lfloor b(a+2)/(b+1)\rfloor+b-3,&a>b,\\
  2n-4+\lfloor 2/n\rfloor,&m=n .
 \end{cases}
\end{equation}
They also expect the same pattern over the reals except when one degree is three. For $(n,n)$ and either order of $(n,n-1)$, $n\ge3$, the numerical prediction is $2n-4$. In particular $2(2n-4)+1=4L-11$ when $n=L-1$. Theorem~\ref{thm:three} attains the predicted leading coefficient from below for real cycles in all three families. A matching asymptotic upper bound remains open here.

\begin{corollary}[Finite-focus cyclicity]\label{cor:finite}
For $n=6,7$ and $(i,j)\in\{(n,n),(n,n-1),(n-1,n)\}$,
\[
 \widehat H_{i,j}= H^*_{i,j}=2n-4.
\]
The same equalities hold when exact degrees are required.
\end{corollary}
\begin{proof}
A finite focus of order $k$ has signed analytic return displacement of order $2k+1$. To recall the local bound, take a line through the equilibrium and use signed radius in polar coordinates. The angular speed stays away from zero nearby. The full-turn map is analytic in the signed radius and in nearby coefficients, with the equilibrium fixed at zero. If necessary translate the unique nearby equilibrium first. By Weierstrass preparation there are at most $2k+1$ zeros near zero, with multiplicity, including the origin. Each small periodic orbit gives two distinct nonzero zeros, one on each side of the line. Hence at most $k$ cycles bifurcate from this focus.

For the indicated caps, remove the quadratic term of $\Phi$ by subtracting a multiple of $P$. A finite focus then gives a nonzero polynomial of order at least three. By \eqref{eq:dict} and Theorems~\ref{thm:jump} and~\ref{thm:exact}, $2k+1\le\rho(n+1)=4(n+1)-11$. This gives the upper bound even with degree caps. Corollary~\ref{cor:cycles} attains it with exact degrees.
\end{proof}

In particular the conjectured real values hold for all six pairs in this corollary, all of which are blank in \cite[Table~1]{cly}. The upper bound in this corollary uses the elimination recorded in Table~\ref{tab:branches}. It does not bound bifurcations from a centre, where the base displacement vanishes identically. For $n=8,9,10$ the certificates attain the predicted counts $12,14,16$ from below. The question about $\rho(L)$ also includes even initial orders above two, outside the nondegenerate focus correspondence.

\paragraph{The quadratic bound of Borodzik and \.{Z}o\l{}\k{a}dek.}
The unequal-degree expression in \eqref{eq:cl} equals $a+b-2-\lfloor(a+1)/(b+1)\rfloor$. On the diagonal this last expression gives $2n-3$, so the distinct diagonal clause in \cite[Remark~1]{bz} matters. For degrees $n,m\ge2$ and a one-branch singularity at the origin of the parametrised curve $(\Phi(t),G(t))$, \cite[Theorem~2]{bz} gives
\[
 H^*_{\mathbb C}(n,m)\le\frac{nm+3n+3m+1}{4}.
\]
Their Remark~2 states that the bound extends to several branches and notes the additional difficulty in the proof. We use no such extension. When $m=n$, the one-branch estimate translates to $R\le(n^2+6n+3)/2$ for the relevant focus pairs. The general upper bound of Theorem~\ref{thm:bounds} still covers higher even initial orders. A germ at $t=0$ alone need not account for every branch of the full curve through the origin.

\subsection{Comparison with earlier bounds}\label{sec:earlier}

Here $C_{\rm loc}(n,m)$ denotes the real finite-focus count with exact degrees $(\deg f,\deg g)=(n,m)$ and $g'(0)>0$. Table~\ref{tab:prior} compares the certified families with selected prior results. For the first two rows Corollary~\ref{cor:finite} also gives upper bounds. No upper bound is asserted for the last three rows.

\begin{table}[htbp]
\centering\small
\caption{Local comparisons. Each row gives the same bound for all three listed pairs. LMT refers to entries in Table~1 of the report version of \cite{lmt}. A dash means no entry for these pairs. HTY is the value of the general lower bound in \cite[Corollary~1.6]{hty}. The final column is a lower bound for $C_{\rm loc}$ from Corollary~\ref{cor:cycles}.}\label{tab:prior}
\begin{tabular}{clrrr}
\toprule
$L$ & $(\deg f,\deg g)$ & LMT & HTY & This work\\
\midrule
7 & $(6,6),\ (6,5),\ (5,6)$ & 8 & 5 & 8\\
8 & $(7,7),\ (7,6),\ (6,7)$ & 9 & 6 & 10\\
9 & $(8,8),\ (8,7),\ (7,8)$ & -- & 7 & 12\\
10 & $(9,9),\ (9,8),\ (8,9)$ & -- & 8 & 14\\
11 & $(10,10),\ (10,9),\ (9,10)$ & -- & 9 & 16\\
\bottomrule
\end{tabular}
\end{table}

The report \cite[Table~1 and discussion on pp.~2--3]{lmt} records 8 for the first row and attributes these entries to Yu and Han \cite{yh}. For the next row it records 9. The same value 9 appears in \cite[Table~I]{gt}, marked there as a lower bound only. For the last three rows the cells are empty. Han, Tian and Yu \cite[Corollary~1.6]{hty} give the general lower bound
\[
 \max\left\{
 \left\lfloor\tfrac{m-2}{3}\right\rfloor+\left\lfloor\tfrac{2n+1}{3}\right\rfloor,\ 
 \left\lfloor\tfrac{n-2}{3}\right\rfloor+\left\lfloor\tfrac{2m+1}{3}\right\rfloor
 \right\}.
\]
It evaluates to $L-2$ on the rows shown. These comparisons concern specific earlier results. The HTY column is not an envelope of all previous constructions. In particular, hyperbolic cycles at lower degrees persist under sufficiently small additions of higher-degree terms.

The polynomial multiplicity method appears in \cite{cl,gt}. The relation between focus order and cyclicity for other polynomial families is studied in \cite{lt}. Bounds for cycles distributed over the plane, such as those in \cite{hr}, concern a different counting problem. The comparison makes no claim of priority.

\paragraph{Additional computations.} For $\deg p\le\alpha<\beta$, $\deg q\le\beta$, $\ord p=2$, the supplementary elimination gives largest finite orders over $\mathbb C$ of $13,15,17,17,19$ for $(\alpha,\beta)=(5,6),(5,7),(5,8),(6,7),(6,8)$, respectively. These equal $2(\alpha+\beta)-9$ in the cases tested. This parameter count does not prove a general formula.

\section{Long runs}\label{sec:long}

The effective order can change only finitely often as $L$ grows. We now describe the final regime with constants that do not depend on $L$. Let $k$ be the smallest $j\ge1$ for which some $A_{j,n}\ne0$, and $r$ the smallest odd such $j$. If $r$ does not exist the sign cannot be found at any length. Assume that $r$ is finite. Put $D=\{k,r\}$, and let $\ell_*$ be the first $n$ for which the $A_{j,n}$, $j\in D$, are linearly independent.

\begin{theorem}\label{thm:long}
Either $k=r=1$, or $k=2<r$. The length $\ell_*$ is finite. There is $u_0>0$ such that for $0<u\le u_0$ and all $L\ge\ell_*$
\begin{equation}\label{eq:long}
C\asymp\log(1/\delta)\max\{\Phi_r,\varepsilon^{-2}\Phi_k\},\qquad \Phi_j=u^{-2}\min\{1,Lu^2\}^{1-j}.
\end{equation}
For $L\ge\ell_*$ the effective order at length $L$ is $r$.
\end{theorem}

So a system passes through finitely many exceptional lengths, where Theorem~\ref{thm:fixed} applies with some $R\ge r$, and then obeys \eqref{eq:long}. For $r=3$, $L\ge\ell_*$ and $2Lu^2\le1$, doubling $L$ divides the sign term of the formula by four and the precision term by two. For $Lu^2\ge1$ longer runs no longer help, up to constants.

\subsection{Asymptotic orthogonality}

Number the hidden states above the starting point and carry the numbering $\Lambda$ along by $\Lambda'=T_e\Lambda$. From every pair $X=(H,\Lambda)$ one can return to the base visible state. The resulting closed path acts as a permutation of finite order, so repeating it restores the numbering. Hence the pairs reachable from a fixed one form an irreducible class, which contains every $H$. Choose for each starting $H$ a pair in this class. By symmetry \eqref{eq:density} does not depend on the choice. Let $\pi$ be the stationary law of $X$ under the base chain, $v_i(X,e)=z_{\Lambda(i)}(H,e)$,
\[
\Gamma_{ih}=\E_{\pi,p_0}v_iv_h,\qquad J_j=\frac1{d^2}\sum_{i,h}\Gamma_{ih}^{\,j}.
\]

\begin{lemma}\label{lem:orth}
For fixed $j,l\ge1$ we have $n^{-(j+l)/2}\,\E_0A_{j,n}A_{l,n}\to\one\{j=l\}J_j/j!$. Moreover $J_j=0$ if and only if $A_{j,n}=0$ for all $n$.
\end{lemma}

\begin{proof}
Fix $i,h$ and complex $s,t$ in a bounded disc. Let
\[
U_\nu=(1+sZ^i_\nu/\sqrt n)(1+tZ^h_\nu/\sqrt n),\qquad b_\nu=\E_0(U_\nu\mid\cF_{\nu-1})=1+st\,c(X_{\nu-1})/n,
\]
with $c(X)=\E_0(v_iv_h\mid X)$. The product $\prod_{\nu\le n}U_\nu/b_\nu$ has mean one and bounded second absolute moment, because each factor has conditional mean one and differs from one by $O(n^{-1/2})$. The averages $n^{-1}\sum_{\nu\le n}c(X_{\nu-1})$ converge to $\Gamma_{ih}$ in $L^2$. Indeed, the equation $(I-P)\phi=c-\pi c$ has a solution by irreducibility, and summation leaves a boundary term and a martingale of variance $O(n)$. So $\prod b_\nu\to\exp(st\Gamma_{ih})$ in $L^2$, and by Cauchy--Schwarz $\E_0\prod U_\nu\to\exp(st\Gamma_{ih})$. The expectations are bounded on fixed circles, so the coefficients of $s^jt^l$ converge. Averaging over $i,h$ gives the first claim.

We have $J_j=\bigl\|\frac1d\sum_iv_i^{\otimes j}\bigr\|^2$ with inner products taken with respect to $\pi p_0$. If this tensor is zero, the average over $i$ of the product of the coefficients at any $j$ admissible pairs $(X,e)$ vanishes, hence every group of $j$ times in \eqref{eq:density} contributes zero. The converse follows from the limit.
\end{proof}

If $J_1>0$ then $k=r=1$. If $J_1=0$ then $\sum_iZ^i_t=0$ at every step. Some $v_i$ is not zero because $r$ is finite, so $J_2>0$ and $k=2<r$. The Gram matrices of $(A_{j,n})_{j\in D}$ are non-decreasing in $n$ by the martingale property. After normalisation by powers of $n$ they converge to a positive diagonal matrix. So $\ell_*<\infty$, and for
\[
W_n=(n^{-j/2}A_{j,n})_{j\in D},\qquad G_n=\E_0W_nW_n^{\mathsf T}
\]
the eigenvalues of $G_n$ lie between two positive constants for all $n\ge\ell_*$.

Let $L\ge\ell_*$ and $k=2$. The odd coefficients of $F$ below $r$ vanish, so $p$ is even up to degree $r-1$, and $T$ is odd up to degree $r-2$. The first odd coefficient of $F(T(w))$ is then at $w^r$, and it is the part of $A_{r,L}$ orthogonal to $A_{2,L}$. It is not zero, so $R=r$. For $k=1$ this is clear. This is the last claim of Theorem~\ref{thm:long}.

\subsection{Upper bound}

We need three facts. First, $\|A_{j,n}\|^2\le b^{2j}\binom nj$. This follows by induction from
\begin{equation}\label{eq:pascal}
B^i_{j,n}-B^i_{j,n-1}=Z^i_nB^i_{j-1,n-1},
\end{equation}
where $B^i_{j,n}$ is the coefficient of $\theta^j$ in the $i$th product in \eqref{eq:density}, by orthogonality of martingale differences, Pascal's identity and Jensen's inequality. Secondly, $\sup_n\E_0\|W_n\|^4<\infty$. By Newton's identities $n^{-j/2}B^i_{j,n}$ is a fixed polynomial in the sums $\sum_\nu(Z^i_\nu/\sqrt n)^\kappa$, $1\le\kappa\le j$. These are bounded for $\kappa\ge2$, and for $\kappa=1$ the bound $\E_0[\exp(tZ^i_\nu/\sqrt n)\mid\cF_{\nu-1}]\le\exp(t^2b^2/(2n))$ controls all moments. Thirdly, $\E_0f_n(ua)^2\le(1+4u^2b^2)^n$ by Jensen's inequality and conditional centring.

Put $s=u\sqrt n$, $\mu_n(a)=\E_{ua}W_n$ and $V=\bigl(s^j(a^j-a'^j)\bigr)_{j\in D}$. We claim that there is $s_0>0$ such that for $s\le s_0$ and $n\ge\ell_*$
\begin{equation}\label{eq:mean}
\mu_n(a)-\mu_n(a')=G_nV+O(s)\|V\|,\qquad\|\mu_n(a)-\mu_n(a')\|\ge c\|V\|.
\end{equation}
The terms with $j\in D$ in \eqref{eq:density} give $G_nV$. The others contribute at most $C\sum_{j\notin D}s^jb^j|a^j-a'^j|/\sqrt{j!}$. Let $k=2$. For even $j\ge4$ we have $|a^j-a'^j|\le j2^j|a^2-a'^2|$. For odd $j>r$ we have $|a^j-a'^j|\le j2^j|a^r-a'^r|$, by the mean value theorem for equal signs and by adding the moduli for opposite signs. Odd $j<r$ do not occur. For $k=1$ use $|a^j-a'^j|\le j2^j|a-a'|$. The series $\sum j(2b)^j/\sqrt{j!}$ converges, and \eqref{eq:mean} follows for small $s_0$ from the bound on the eigenvalues of $G_n$.

If $|a-a'|>\varepsilon$, then $\|V\|\ge2s^r$ for opposite signs and $\|V\|\ge\varepsilon s^k$ for equal signs. Take $n=\min(L,\lfloor s_0^2/u^2\rfloor)$ and $u_0$ so small that $n\ge\ell_*$. By the second and third facts $\E_{ua}\|W_n\|^2$ is bounded. From the mean of $W_n$ over $M$ independent runs choose the nearest point $\mu_n(\hat a)$, $\hat a\in K$. By \eqref{eq:mean} and Chebyshev's inequality
\[
M=\bigl\lceil C_1\max(s^{-2r},\varepsilon^{-2}s^{-2k})\bigr\rceil
\]
runs suffice for failure probability $\frac18$, and medians reduce it to $\delta$ as in Theorem~\ref{thm:fixed}. Since $nu^2\asymp\min(1,Lu^2)$, we have $ns^{-2j}\asymp\Phi_j$, and the total number of steps is of the order in \eqref{eq:long}.

\subsection{Lower bound}

Let first $r>1$ and $Lu^2\le s_0^2$. For a stopping time $\tau\le L$ and $j\ge1$
\begin{equation}\label{eq:stop}
\E_0A_{j,\tau}^2\le b^{2j}L^{j-1}\,\E_0\tau .
\end{equation}
Indeed, for $j=1$ sum the conditional variances. For $j>1$, \eqref{eq:pascal} gives
\[
\E_0(B^i_{j,\tau})^2\le b^2\sum_{\nu\le L}\E_0\bigl[\one\{\tau\ge\nu\}(B^i_{j-1,\nu-1})^2\bigr]\le b^2L\,\E_0(B^i_{j-1,\tau})^2,
\]
because on $\{\tau\ge\nu\}$ the value at $\nu-1$ is the value at $\tau\wedge(\nu-1)$, and the squares form a submartingale. Induction and Jensen's inequality give \eqref{eq:stop}.

By $\log(1+x)\ge x-x^2$ for $|x|\le\frac12$, convexity and $\sum_iZ^i_t=0$ we have $f_\tau(ua)\ge\exp(-4b^2u^2\tau)\ge c>0$ on every path. In particular $\E_{ua}\tau\ge c\,\E_0\tau$. For the pairs $(1,-1)$ and $(1,1+3\varepsilon)$ put $(h,\eta)=(r,1)$ and $(k,\varepsilon)$ respectively. The terms of degree less than $h$ cancel in $f_\tau(ua)-f_\tau(ua')$, and $|a^j-a'^j|\le3\eta j2^j$. So \eqref{eq:stop} yields
\begin{equation}\label{eq:klstop}
\KL(P^\tau_{ua}\|P^\tau_{ua'})\le c^{-1}\E_0\bigl(f_\tau(ua)-f_\tau(ua')\bigr)^2\le C\eta^2u^{2h}L^{h-1}\,\E_{ua}\tau ,
\end{equation}
where the series in $j$ converges if $2bs_0<1$. The passage to interleaved runs in the proof of Theorem~\ref{thm:fixed} applies without change. It gives $\E_{ua}N\ge c\log(1/\delta)\,\eta^{-2}u^{-2h}L^{1-h}$, and $u^{-2h}L^{1-h}=u^{-2}(Lu^2)^{1-h}$.

If $r=1$ or $Lu^2>s_0^2$, then $\Phi_r$ and $\Phi_k$ are both of order $u^{-2}$, and the local pair suffices. Reveal the hidden starting states. Every step then has conditional divergence $O(u^2\varepsilon^2)$ by the transition formula, and the starts carry no information. The chain rule gives a total of $O(u^2\varepsilon^2\,\E_{ua}N)$. This completes the proof of Theorem~\ref{thm:long}.\hfill$\square$

\section{What remains open}\label{sec:open}

\noindent\textbf{Question 1.} Is $\rho(L)=4L-11$ for all $L\ge4$?

The parameter count and the diagonal prediction in \eqref{eq:cl} motivate this formula. The two questions differ in scope as explained in Section~\ref{sec:prediction}. The upper bound is open here already at $L=9$. One must exclude dependencies among the odd equations that permit a larger finite order. On the lower-bound side, Proposition~\ref{prop:witness} gives real solutions at $L=9,10,11$. The next case for this construction is $L=12$. Corollary~\ref{cor:round} reduces the shortfall from the proposed value to at most $O(\sqrt L)$. A construction attaining the full value at every length would avoid separate real-root certificates.

\smallskip\noindent\textbf{Question 2.} Does $\rho(L)$ grow linearly?

Our upper bound is quadratic and the general lower bound is linear. The upper bound uses the degrees of the curves $P=0$ and $Q=0$ in Theorem~\ref{thm:bounds}. Their divided-difference structure may give further restrictions.

\smallskip\noindent\textbf{Question 3.} Which sequences of effective orders $R(L)$ can occur in a single system?

They are non-increasing, with order $\infty$ when the sign is unidentifiable. Theorem~\ref{thm:jump} prescribes one jump. Table~\ref{tab:real} does not describe the successive lengths of one system.

\section{Computations}\label{sec:repro}

The supplement contains five mathematical checks, a replay script, the certificates and reference outputs. The two interval programs and the Chebyshev check require only standard Python 3.10 or later. Their computations use exact integer comparisons. No root search or floating-point tolerance is needed to validate a witness.

\begin{itemize}
\item \texttt{check\_systems.py} checks the likelihood construction on small examples by rational enumeration, the odd-length family of Theorem~\ref{thm:bounds} through $L=15$, and the shear identity on 200 rational pairs.
\item \texttt{check\_chebyshev.py} verifies the degree splits in Table~\ref{tab:cheb} and the rank argument for every admissible $(L,d)$ through $L=25$. It computes the three matrices directly by Lagrange inversion at a reduction of the cyclotomic centre modulo a prime. Each nonzero minor proves a characteristic-zero rank lower bound for that case. The general theorems use no numerical rank assumptions.
\item \texttt{largest\_order.py} uses Singular over $\mathbb Q$ for the branch calculations in Table~\ref{tab:branches}. A complete rerun reproduced the reference output exactly. The upper bounds in Theorem~\ref{thm:exact} rely on this computation.
\item \texttt{verify\_bounds.py} checks \eqref{eq:contraction}, \eqref{eq:oddlead} and the degree conditions for the five boxes in Proposition~\ref{prop:witness}. Its data files are part of the proof.
\item \texttt{verify\_unfolding.py} checks the fifteen full Jacobians by an additional route. In \eqref{eq:contraction} the distance of the root to the centre is at most $10^{-65}/(1-10^{-12})<10^{-64}$. On this smaller box the program differentiates the Lagrange inversion formula
\[
 o_j=\frac1j[t^{j-1}]\Phi'(t)\left(P(t)/t^2\right)^{-j/2}.
\]
It includes the derivatives of the degree-cancelling ratios. A rational approximation $A_*$ to the inverse midpoint Jacobian gives $\|I-A_*J\|_\infty<1$ throughout each box. The interval inclusion of zero in a lower coefficient alone would not prove its vanishing. Exact vanishing follows from \eqref{eq:square} and the argument in Corollary~\ref{cor:cycles}.
\end{itemize}

The new lower bounds and the existence of the small cycles do not depend on the Gr\"obner basis computation. The analytic passage from regularity to hyperbolic limit cycles is given in the proof of Corollary~\ref{cor:cycles}.

\paragraph{Note on AI use.} This work was directed by the author and produced with substantial use of large language models (OpenAI ChatGPT, Anthropic Claude). The proofs have not been formalised in a proof assistant. Comments and corrections are welcome.

\end{document}